\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Minimum Perimeter of a Pentagon with Prescribed Boundary Self-Chebyshev Radius},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\isqrt}{isqrt}

\title{The Minimum Perimeter of a Pentagon with\\
       Prescribed Boundary Self-Chebyshev Radius}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\delta(P)$ be the least radius of a disk that covers a convex
pentagon $P$ and has its center on $\partial P$. We prove that the
perimeter $L(P)$ is at least $10\tan(\pi/10)\,\delta(P)$, with equality
exactly for regular pentagons. This settles the pentagonal case of the
conjecture on odd polygons reported by Nikitenko and Nikonorov.
We also prove that if the minimum width of $P$ is less than $\delta(P)$,
then its perimeter exceeds $13\delta(P)/4$. The key step is a
computer-assisted proof that whenever $L(P)\le 13\delta(P)/4$, for
each side line there is a vertex that is uniquely farthest from its
own orthogonal projection onto that line. This property forces the
minimum width to equal $\delta(P)$.
\end{abstract}

\section{Introduction}

How small can the perimeter of a convex polygon be if every point on
its boundary has another boundary point at distance at least one?
For closed rectifiable curves, Falconer's theorem~\cite{Falconer}
gives the lower bound $\pi$, attained by plane curves of constant
width one. Fixing the number of sides changes both the optimal
constant and the equality problem. Walter~\cite{Walter} proved that
the equilateral triangle minimizes perimeter among triangles under
this constraint. For quadrilaterals, Nikitenko and Nikonorov
\cite[Theorem~1]{NN} showed that the minimizer is a particular kite,
called the magic kite. They also reported a conjecture based on
Nikitenko's computations that for odd $n$ every minimizing $n$-gon
is regular~\cite[\S9]{NN}. We prove this conjecture for $n=5$.

Throughout, $P$ is a closed convex pentagonal region in $\R^2$ with
nonempty interior. We allow redundant vertices on straight sides.
Write $L=L(P)$ for its perimeter and $|\cdot|$ for the Euclidean norm.
For $q\in\R^2$ set
\[
 R(q)=\max_{y\in\partial P}|q-y|,
 \qquad
 \delta=\delta(P)=\min_{q\in\partial P}R(q).
\]
Thus $\delta(P)$ is the self-Chebyshev radius of $\partial P$.
A disk covering the boundary covers $P$ by convexity. For a unit
vector $u$, define the directional width and the minimum width by
\[
 w_P(u)=\max_{p\in P}u\cdot p-\min_{p\in P}u\cdot p,
 \qquad
 w=w(P)=\min_{|u|=1} w_P(u).
\]
The extrema exist by compactness and continuity, and $w,\delta>0$.

\begin{theorem}\label{thm:main}
Every convex Euclidean pentagon satisfies
\begin{equation}\label{eq:sharp}
 L(P)\ge 10\tan(\pi/10)\,\delta(P),
\end{equation}
with equality if and only if $P$ is regular. Moreover,
\begin{equation}\label{eq:gap}
 w(P)<\delta(P) \quad\Longrightarrow\quad
 L(P)>\frac{13}{4}\,\delta(P).
\end{equation}
In particular,
\[
 \inf_{\substack{P\ \mathrm{convex\ pentagon}\\ w(P)<\delta(P)}}
 \frac{L(P)}{\delta(P)}
 \ \ge\ \frac{13}{4}\ >\ 10\tan(\pi/10).
\]
\end{theorem}

The sharp width inequality of Audet, Hansen and Messine
\cite[Theorem~1]{AHM} gives $L\ge 10\tan(\pi/10)\,w$ for pentagons.
For the relation between the width problem and Reinhardt polygons,
see Hare and Mossinghoff~\cite{HM}. A supporting line through any
boundary point gives $w\le\delta$, so the width inequality yields
\eqref{eq:sharp} when $w=\delta$. The difficulty is to control the
perimeter when $w<\delta$.

We show that $L\le 13\delta/4$ forces $w=\delta$. The argument
examines the disk centered at the perpendicular foot of a vertex
on a side line, with that vertex on the circle. If such a disk covers
$P$, its radius is the width normal to the side. The center may lie
outside the side segment, but projection onto $P$ still gives a
lower bound of $\delta$ for the radius. Section~\ref{sec:geometry}
turns this observation into a criterion for $w=\delta$ and gives
the geometric part of the proof. Section~\ref{sec:finite} proves
the criterion applies under the perimeter bound by an exhaustive
subdivision in six real variables using integer arithmetic.
Appendix~\ref{sec:corners} gives two further verifications based on
the corners of the boxes.

\section{The geometric reduction}\label{sec:geometry}

Label the vertices $p_0,\dots,p_4$ in clockwise order, with indices
taken modulo five. Convexity of the norm on each segment gives
\begin{equation}\label{eq:vertices}
 R(q)=\max_{0\le k\le 4}|q-p_k|\qquad(q\in\R^2).
\end{equation}

\subsection{Supporting lines and perpendicular feet}

\begin{lemma}\label{lem:support}
We have $w\le\delta$. Moreover, $R(q)\ge\delta$ for every point
$q$ on any supporting line of $P$.
\end{lemma}

\begin{proof}
For $q\in\partial P$ take an inward unit normal $u$ to a supporting
line at $q$. A vertex $p_k$ maximizing $p\mapsto u\cdot p$ satisfies
\[
 R(q)\ge |p_k-q|\ge u\cdot(p_k-q)=w_P(u)\ge w.
\]
Minimizing over $q$ proves the first assertion.

If $q$ lies on a supporting line and belongs to $P$, then
$q\in\partial P$. Otherwise let $z$ be a nearest point of $P$ to
$q$. We have $z\in\partial P$. For every $y\in P$, minimizing squared
distance to $q$ along $[z,y]$ gives $(q-z)\cdot(y-z)\le 0$. Hence
\[
 |q-y|^2\ge |q-z|^2+|z-y|^2.
\]
It follows that $R(q)\ge R(z)\ge\delta$.
\end{proof}

For the side $[p_i,p_j]$ with $j=i+1$, let $n$ be the clockwise
quarter-turn of $p_j-p_i$, so that $n$ points inward. Given a vertex
$p_k$, put $H=n\cdot(p_k-p_i)$. We will use the condition
\begin{equation}\label{eq:foot}
 H>0,\qquad
 2H\,n\cdot(p_k-p_\ell)>|n|^2|p_k-p_\ell|^2
 \quad(\ell\ne k).
\end{equation}
Indeed, for the perpendicular foot $q=p_k-Hn/|n|^2$ on the side
line, one has
\[
 |q-p_\ell|^2-|q-p_k|^2
 =|p_k-p_\ell|^2-\frac{2H}{|n|^2}\,n\cdot(p_k-p_\ell).
\]
Thus \eqref{eq:foot} says that $p_k$ has positive height and is the
unique farthest vertex from $q$. It also implies that $p_k$ uniquely
maximizes $p\mapsto n\cdot p$ among the vertices. Consequently
\begin{equation}\label{eq:height}
 w_P(n/|n|)=H/|n|=R(q)\ge\delta
\end{equation}
by Lemma~\ref{lem:support}.

\begin{lemma}\label{lem:criterion}
If every side admits a vertex satisfying \eqref{eq:foot}, then
$w=\delta$.
\end{lemma}

\begin{proof}
Consider the difference polygon $K=P-P=\{x-y:x,y\in P\}$. Its
support function is $h_K(u)=\max_{z\in K}u\cdot z=w_P(u)$ for
$|u|=1$. The maximizing face of $K$ in direction $u$ is the
Minkowski sum of the maximizing faces of $P$ and $-P$ in that
direction, since the two points in the sum can be chosen independently.
In the plane these faces are points or segments perpendicular to $u$.
Thus the outward side normals of $K$ are precisely the outward side
normals of $P$ together with their negatives.

By \eqref{eq:height} and $w_P(u)=w_P(-u)$, every outward unit side
normal $u$ of $K$ satisfies $h_K(u)\ge\delta$. Each defining side
half-plane of $K$ therefore contains the closed disk of radius
$\delta$ centered at the origin. Their intersection contains this
disk, whence $h_K(u)\ge\delta$ for every unit vector $u$. This gives
$w\ge\delta$, and Lemma~\ref{lem:support} gives the reverse inequality.
\end{proof}

\subsection{The width inequality and its equality case}

We include a proof of the pentagonal case of the width inequality
\cite[Theorem~1]{AHM} to explain why regularity of the difference
polygon in the equality case forces regularity of $P$.

\begin{proposition}\label{prop:width}
For a convex pentagon, $L\ge 10\tan(\pi/10)\,w$. Equality forces
$P$ to be regular.
\end{proposition}

\begin{proof}
Merge collinear sides of $K=P-P$. By the face description in
Lemma~\ref{lem:criterion}, the resulting polygon has $m\le 10$ sides.
For each side normal, the length of the corresponding face is the
sum of the two face lengths in $P$ and $-P$, counting a point as
having length zero. Summing over the normals gives $L(K)=2L$.

Let $u_a$ be the outward unit side normals of $K$ in counterclockwise
order and set $h_a=h_K(u_a)\ge w$, with indices modulo $m$.
Write $\alpha_a$ for the counterclockwise angle from $u_a$ to
$u_{a+1}$. Then $0<\alpha_a<\pi$ and $\sum_a\alpha_a=2\pi$.
Let $v_a$ be the counterclockwise quarter-turn of $u_a$. On the line
$h_a u_a+t v_a$ the intersections with the preceding and following
side lines have respective parameters
\[
 -\frac{h_{a-1}-h_a\cos\alpha_{a-1}}{\sin\alpha_{a-1}},
 \qquad
 \frac{h_{a+1}-h_a\cos\alpha_a}{\sin\alpha_a},
\]
as follows by taking scalar products with $u_{a-1}$ and $u_{a+1}$.
Subtracting the parameters and grouping terms by angle yields
\begin{align*}
 2L&=\sum_a(h_a+h_{a+1})\tan(\alpha_a/2)\\
    &\ge 2w\sum_a\tan(\alpha_a/2)
     \ge 2wm\tan(\pi/m)
     \ge 20w\tan(\pi/10).
\end{align*}
The second inequality follows from strict convexity of $\tan x$ on
$(0,\pi/2)$. The last uses the strict increase of $\tan x/x$ there,
which follows from the same convexity and $\tan 0=0$.

Equality requires $m=10$, $h_a=w$ and $\alpha_a=\pi/5$ for all $a$.
Hence $K$ is a regular decagon. Its ten side normals must come from
ten distinct normals of the two summands. Each side of $P$ therefore
has the length of a side of $K$. Orient both boundaries
counterclockwise for the rest of the argument. The directed edges of
$P$ select one direction from each antipodal pair of edge directions
of $K$.

Take the unit vectors $v_0',\ldots,v_4'$ in alternate edge directions
of $K$. They sum to zero and represent the five antipodal pairs.
Closure of $P$ gives $\sum_i\epsilon_i v_i'=0$ with
$\epsilon_i\in\{-1,1\}$. Adding and subtracting the two relations
shows that the vectors in each sign class sum to zero. If both signs
occur, the smaller class contains one or two vectors, which cannot
sum to zero since no two are opposite. Thus all signs agree.
Convexity puts the chosen directions in cyclic order, giving a
regular pentagon.
\end{proof}

\subsection{Proof of the main result}

The following lemma is the only computer-assisted step. We prove it
in Section~\ref{sec:finite}.

\begin{lemma}\label{lem:finite}
If a convex pentagon satisfies $L\le 13\delta/4$, then for each side
there is a vertex $p_k$ satisfying \eqref{eq:foot} for that side.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First, the two constants satisfy
\begin{equation}\label{eq:constants}
 10\tan(\pi/10)=\frac{10}{\sqrt{5+2\sqrt5}}<\frac{13}{4}.
\end{equation}
Indeed, for $c=\cos(\pi/5)$ the identity
$\cos(3\pi/5)=-\cos(2\pi/5)$ gives $(c+1)(4c^2-2c-1)=0$.
Substituting $c=(1+\sqrt5)/4$ into the half-angle formula gives
the stated value. The comparison reduces to $755<338\sqrt5$, since
$755^2=570025<571220=5\cdot338^2$.

If $L\le 13\delta/4$, Lemmas~\ref{lem:finite} and~\ref{lem:criterion}
give $w=\delta$. Proposition~\ref{prop:width} now proves
\eqref{eq:sharp}, with equality possible only for a regular pentagon.
If $L>13\delta/4$, the inequality in \eqref{eq:sharp} is strict by
\eqref{eq:constants}.

For a regular pentagon with circumradius $\rho$ and apothem
$a=\rho\cos(\pi/5)$, the vertex opposite each side has height
$\rho+a$ above its line. Every boundary point is therefore at distance
at least $\rho+a$ from some vertex. At a side midpoint every vertex
is within distance $\rho+a$ by the triangle inequality through the
center. Hence $\delta=\rho+a$ and
\[
 \frac L\delta=\frac{10\sin(\pi/5)}{1+\cos(\pi/5)}
              =10\tan(\pi/10).
\]

Finally, $w<\delta$ excludes the case $L\le13\delta/4$, proving
\eqref{eq:gap} and the claimed bound on the infimum. The restricted
class is nonempty. The convex pentagon with successive vertices
$(0,0),(4,0),(4,1),(2,2),(0,1)$ has width at most $2$ by vertical
projection, while the pair $(0,0),(4,1)$ gives
$\delta\ge\sqrt{17}/2>2$ by the triangle inequality.
\end{proof}

\section{Proof of the finite lemma}\label{sec:finite}

We cover the normalized pentagons by two six-dimensional boxes.
On a given subbox we seek either a boundary point whose distance to
every vertex is less than $4L/13$, or a vertex for each side that
satisfies \eqref{eq:foot}. In the first case the boundary point moves
with the vertices, keeping a fixed parameter on a fixed side. This
allows us to estimate the change in each distance together with the
change in a linear lower bound for the perimeter.

\subsection{Normalization}

Scale the diameter of $P$ to $N=1024$. A diameter is attained by two
vertices, since the distance between two points is convex in each
argument separately. The shorter path in the five-edge cycle between
these vertices, measured in number of edges, has length $d=1$ or $2$.
Choose the initial endpoint so this path runs clockwise. After a
cyclic relabeling, translation and rotation we have
\[
 p_0=(0,0),\qquad p_d=(N,0).
\]
Distances to these two vertices put every abscissa in $[0,N]$ and
every ordinate in $[-N,N]$. Every triple of vertices in clockwise
cyclic order has nonpositive oriented area. Applying this to
$(p_0,p_i,p_d)$ for $0<i<d$ and $(p_0,p_d,p_i)$ for $d<i<5$ gives
the two initial boxes $\mathcal B_d$ defined by
\begin{equation}\label{eq:boxes}
 p_i\in
 \begin{cases}
  {[0,N]\times[0,N]} & (0<i<d),\\
  {[0,N]\times[-N,0]} & (d<i<5).
 \end{cases}
\end{equation}
Each box has three free vertices. Its center and corners need not
form convex pentagons.

On any subbox write
\[
 p_\ell=z_\ell+e_\ell,\qquad z_\ell=(x_\ell,y_\ell),\qquad
 |e_{\ell,x}|\le r_\ell,\quad |e_{\ell,y}|\le s_\ell.
\]
The two fixed vertices have zero error bounds. All centers and
half-lengths in the subdivision are integers. The errors range over
the full closed real intervals. Each successful test certifies its
conclusion for every normalized convex pentagon in the box.

\subsection{Four tests for a box}\label{sec:tests}

We apply the tests in the order given below and stop at the first
success. In the formulas for a side, $j=i+1$ modulo five.

\paragraph{Test 1. Diameter.}
For each pair $i,j$ of distinct indices set
\[
 u=\max\{0,|x_i-x_j|-r_i-r_j\},\qquad
 v=\max\{0,|y_i-y_j|-s_i-s_j\}.
\]
These are the distances between the corresponding coordinate
intervals. If $u^2+v^2>N^2$ for some pair, the box contains no
normalized pentagon.

\paragraph{Test 2. A linear bound for the perimeter.}
Fix $W=32768$. For side $i$ let $\Delta=z_j-z_i$. If $\Delta=0$
take $b_i=0$. Otherwise truncate each component of
$(4W/13)\Delta/|\Delta|$ toward zero to obtain $b_i\in\mathbb Z^2$.
Explicitly, the component corresponding to $\xi$ in
$\Delta=(\xi_1,\xi_2)$ has the sign of $\xi$ and magnitude
\[
 \isqrt\left(
  \left\lfloor\frac{(4W\xi)^2}{169(\xi_1^2+\xi_2^2)}\right\rfloor
 \right),\qquad
 \isqrt(a)=\lfloor\sqrt a\rfloor.
\]
Since $|b_i|\le4W/13$, setting $G_\ell=(g_\ell,h_\ell)=b_{\ell-1}-b_\ell$
gives a linear function of the vertex tuple $p$ satisfying
\begin{equation}\label{eq:linear}
 F(p)=\sum_i b_i\cdot(p_{i+1}-p_i)
     =\sum_\ell G_\ell\cdot p_\ell
     \le \frac{4W}{13}L.
\end{equation}
Its value at the center and its minimum on the box are respectively
\[
 M=\sum_\ell G_\ell\cdot z_\ell,\qquad
 B_0=M-\sum_\ell\bigl(|g_\ell|r_\ell+|h_\ell|s_\ell\bigr).
\]
If $B_0>WN$, then $F(p)>W\delta$ since $\delta\le N$. Thus
$L>13\delta/4$.

\paragraph{Test 3. A covering disk centered on a side.}
Use this test only when $B_0>0$. For each side choose a single integer
$t\in[0,W]$ by the rule below. Throughout the box the point
\[
 q=\frac{(W-t)p_i+t p_j}{W}
\]
lies on the corresponding segment. For a fixed vertex index $k$ put
\[
 c_\ell=W\ind_{\{\ell=k\}}-(W-t)\ind_{\{\ell=i\}}-t\ind_{\{\ell=j\}},
 \qquad (u,v)=\sum_\ell c_\ell z_\ell.
\]
Then $W(p_k-q)=(u,v)+\sum_\ell c_\ell e_\ell$. Define
\begin{align*}
 E_x&=\sum_\ell |c_\ell|r_\ell,\qquad
 E_y=\sum_\ell |c_\ell|s_\ell,\\
 J&=\sum_\ell\bigl(|u c_\ell-Mg_\ell|r_\ell
                  +|v c_\ell-Mh_\ell|s_\ell\bigr).
\end{align*}
We require
\begin{equation}\label{eq:trial}
 u^2+v^2+2J+E_x^2+E_y^2<M^2.
\end{equation}
To see why this suffices, let $e=\sum_\ell c_\ell e_\ell$ and
$\eta=\sum_\ell G_\ell\cdot e_\ell$. Expanding both squares gives
\begin{align*}
 W^2|p_k-q|^2-F(p)^2
  &=u^2+v^2-M^2+2\bigl((u,v)\cdot e-M\eta\bigr)
    +|e|^2-\eta^2\\
  &\le u^2+v^2-M^2+2J+E_x^2+E_y^2 .
\end{align*}
Here we combine the two linear terms in each coordinate error before
taking absolute values. In particular, cancellation between a change
in the displacement and a change in $F$ is retained.

The test succeeds if, for one side and its chosen $t$,
\eqref{eq:trial} holds for all five vertices. Since $F(p)\ge B_0>0$,
equations~\eqref{eq:vertices} and~\eqref{eq:linear} then give
\[
 W\delta\le WR(q)<F(p)\le 4WL/13.
\]

\smallskip
\noindent\emph{Choice of the trial point.}
We use the farthest vertex at the box center to choose a direction
along the side in each of six steps. Start with $m=64$ and put
$\Delta=z_j-z_i$. For $a=32,16,8,4,2,1$ in this order, form
\[
 D_k=128(z_i-z_k)+m\Delta\qquad(0\le k\le4).
\]
Choose the smallest index $k$ maximizing $|D_k|^2$. Replace $m$ by
$m-a$ if $D_k\cdot\Delta>0$ and by $m+a$ otherwise. After the last
step take $t=mW/128$. Since $1\le m\le127$ and $128$ divides $W$,
this is an integer strictly between $0$ and $W$. The proof uses
only the inequalities at the resulting parameter and requires no
optimality of the trial point.

\paragraph{Test 4. Perpendicular feet on all five side lines.}
For each side define
\begin{align*}
 (a,b)&=(y_j-y_i,x_i-x_j),&
 (A,B)&=(s_i+s_j,r_i+r_j),\\
 C&=(|a|+A)^2+(|b|+B)^2.
\end{align*}
The components of the actual normal $n$ differ from $a,b$ by at
most $A,B$, respectively, so $|n|^2\le C$. Choose the smallest
index $k$ maximizing $a x_k+b y_k$. For each $\ell$ set
\begin{align*}
 (u,v)&=z_k-z_\ell, & (R,S)&=(r_k+r_\ell,s_k+s_\ell),\\
 U&=|u|+R, & V&=|v|+S.
\end{align*}
Put
\[
 D_\ell=au+bv-|a|R-|b|S-AU-BV,\qquad E_\ell=U^2+V^2 .
\]
Then
\[
 n\cdot(p_k-p_\ell)\ge D_\ell,\qquad |p_k-p_\ell|^2\le E_\ell .
\]
For the first bound, the scalar product with $(a,b)$ loses at most
$|a|R+|b|S$ from its central value. The error in the normal contributes
at worst $-AU-BV$ against the full difference $p_k-p_\ell$.

Check the inequalities
\begin{equation}\label{eq:intervalfoot}
 D_i>0,\qquad 2D_iD_\ell>CE_\ell\quad(\ell\ne k).
\end{equation}
The first excludes $k=i$, and the product inequalities imply
$D_\ell>0$ for every $\ell\ne k$. Since $H\ge D_i$, multiplication
of the lower bounds is valid and gives \eqref{eq:foot}. Test~4
succeeds precisely when \eqref{eq:intervalfoot} holds on all five
sides, with $k$ chosen separately for each side.

\subsection{Exhaustion of the two boxes}\label{sec:traversal}

Order the six free coordinates by increasing vertex index, taking
the abscissa before the ordinate of each vertex. Number the coordinates
from $0$ to $5$. At depth $h$ bisect coordinate $h\bmod 6$ whenever
all four tests fail. The divisibility check below ensures that both
children have integer centers and half-lengths. The notation
$B[r]$ denotes interval number $r$ of a box $B$.

\begin{samepage}
\begin{small}
\begin{verbatim}
visit(B, h):
    for j in [1, 2, 3, 4]:
        if test j succeeds on B:
            leaves[j] += 1
            return
    r = h mod 6
    [a, b] = B[r]
    if b <= a or (b-a) mod 4 != 0:
        halt with failure
    splits[h] += 1
    m = (a+b)/2
    visit(B with B[r] replaced by [a, m], h+1)
    visit(B with B[r] replaced by [m, b], h+1)

for d in [1, 2]:
    set all counters to zero
    visit(the initial box for d, 0)
    report counters
\end{verbatim}
\end{small}
\end{samepage}

Both traversals finish without failure. Table~\ref{tab:main} gives
the counts, with the root at depth zero. The columns headed by tests
count leaves according to the first successful test.

\begin{table}[htbp]
\centering
\caption{Subdivision of the boxes in \eqref{eq:boxes}. Depth is the
maximum depth visited.}\label{tab:main}
\small
\begin{tabular}{@{}crrrrrrr@{}}
\hline
$d$ & Splits & Test 1 & Test 2 & Test 3 & Test 4 & Visits & Depth\\
\hline
1 & 5\,783 & 1\,596 & 5 & 4\,183 & 0 & 11\,567 & 23\\
2 & 175\,833 & 26\,034 & 2 & 137\,893 & 11\,905 & 351\,667 & 40\\
\hline
\end{tabular}
\end{table}

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:finite}]
Every normalized pentagon belongs to at least one of the two initial
boxes. At each split the two closed children cover the parent,
including the bisecting hyperplane. A pentagon with $L\le13\delta/4$
cannot belong to a leaf accepted by Test~1, which excludes a diameter
of $N$, or by Test~2 or~3, which gives $L>13\delta/4$. Thus every
leaf containing it passes Test~4. This proves \eqref{eq:foot} on
each side. The inequalities in \eqref{eq:foot} are homogeneous under
scaling, so the conclusion holds at the original diameter.
\end{proof}

\paragraph{Reproducing the subdivision.}
The accompanying program uses Python integers and the integer square
root from the standard library. Run the following command from the
project directory with Python 3.8 or later.
\begin{verbatim}
python verify/check_main.py
\end{verbatim}
For comparison, the numbers of splits at successive depths, starting
at zero and omitting trailing zeros, are
\begin{small}
\begin{verbatim}
d = 1
1 2 4 8 16 32 64 112 189 299 404 537 439 563 662 891
538 631 102 102 100 63 24

d = 2
1 2 4 8 16 32 64 114 186 324 531 876 1215 1843 2539 3240
3924 4468 4173 5720 7154 8448 8858 8465 6293 7981 9111
10452 10467 10550 8155 11360 11967 11459 8141 4522 1384
1370 376 40
\end{verbatim}
\end{small}

This program and the two in Appendix~\ref{sec:corners} distribute the
work among at most eight processes. Upon first reaching depth $12$,
the initial traversal saves each box before testing it. A worker
visits the saved box at depth $12$ and completes the entire subtree.
Every node at depth at least $12$ belongs to exactly one such subtree.
Adding all returned counts to those from depths $0$ through $11$
therefore gives precisely the serial counts. A failure in any subtree
causes the calculation to fail.

\section{Further questions}

Theorem~\ref{thm:main} bounds the infimum of $L/\delta$ over pentagons
with $w<\delta$ away from the unrestricted minimum. What is the exact
restricted infimum, and which pentagons can occur as limits of
minimizing sequences after diameter normalization?

For polygons with more sides, the supporting-line argument of
Lemmas~\ref{lem:support} and~\ref{lem:criterion} still applies.
For example, the width inequality of Audet, Hansen and Messine
\cite{AHM} gives $L\ge 14\tan(\pi/14)\,w$ for heptagons. A natural
question is whether there exists a constant $c>14\tan(\pi/14)$
such that every convex heptagon with $L\le c\delta$ satisfies
$w=\delta$.

\appendix
\section{Verification by corner inequalities}\label{sec:corners}

We give two ways to verify the covering argument using inequalities
at the $2^6=64$ corners of a box. The first uses the subdivision of
Section~\ref{sec:traversal}. The second builds a different subdivision
using only the corner inequalities and the diameter test.

\subsection{Certificates at the corners}

Test~1 uses the gaps between closed coordinate intervals. For Tests~2
and~3, fix the five vectors $b_i$ on the box, check
$169|b_i|^2\le16W^2$ directly, and evaluate $F$ by its edge sum
in \eqref{eq:linear}. For Test~2 it suffices to check $F>WN$ at
every corner by affinity. For Test~3, fix one side and one integer
$t\in[0,W]$ for the whole box. At every corner require
\[
 F(p)>0,\qquad W^2|p_k-q|^2<F(p)^2\quad(0\le k\le4).
\]
For each $k$ the function $p\mapsto W|p_k-q|-F(p)$ is convex, since
$p_k-q$ is linear in the vertices. Every point of the box is a convex
combination of its corners, so strict negativity at all corners
implies strict negativity throughout the box.

For Test~4 choose one $k$ per side as in Section~\ref{sec:tests}.
With extrema now taken over the corners, set
\[
 D_\ell=\min n\cdot(p_k-p_\ell),\qquad
 E_\ell=\max |p_k-p_\ell|^2,\qquad
 C=\max |n|^2 .
\]
Each term in the expansion of the dot product is a signed product
of an abscissa and an ordinate. Thus the dot product is affine in
each scalar coordinate separately. Interpolating one coordinate at
a time proves the lower bound $D_\ell$ on the full box. Convexity
of squared norms gives the upper bounds $E_\ell$ and $C$ there.
Checking \eqref{eq:intervalfoot} with these bounds proves
\eqref{eq:foot}.

Both verifications exploit the product structure of the corners.
There are eight endpoint choices $X$ for the three free abscissae and
eight choices $Y$ for the ordinates. Write
\[
 F=F_x(X)+F_y(Y),\qquad f=\min_X F_x(X)+\min_Y F_y(Y).
\]
For a fixed trial and vertex, the two squared components give
$W^2|p_k-q|^2=A(X)+B(Y)$. If $f>0$ and
$\max_X A(X)+\max_Y B(Y)<f^2$, the distance test follows at once.
If $f>0$ and this estimate is inconclusive, compare
\[
 A(X)+B(Y)<\bigl(F_x(X)+F_y(Y)\bigr)^2
\]
for each pair, stopping at the first failure. The squared norms in
Test~4 admit the same separation of their maxima. The minimum of the
dot product uses all pairs $(X,Y)$.

\subsection{Checking the original subdivision}

The following command reconstructs the boxes from interval endpoints.
\begin{verbatim}
python -B verify/check_corners.py
\end{verbatim}
The program uses the main calculation to decide when to split and
which test to verify. It also uses the chosen vectors $b_i$ and, for
Test~3, the successful pair $(i,t)$. It verifies each acceptance by
the preceding criteria, independently of the error estimate in
\eqref{eq:trial} and the formulas for the bounds in Test~4.
This gives the counts and depths of Table~\ref{tab:main}. For each
root the sum of the six-dimensional leaf volumes is $1024^6$.

\subsection{A separate subdivision}

A second implementation imports neither of the preceding programs.
It can be run with third-party packages disabled.
\begin{verbatim}
python -I -S -B verify/audit_a_check.py
\end{verbatim}
This implementation sets $N=4096$, $W=8192$ and reverses the order
of the six coordinates. It stores integer endpoints and requires a
positive even interval length at each split. The sums of the two
endpoints give doubled center coordinates, which preserve the unit
directions used to choose the vectors $b_i$ and the signs used in
the trial rule. In that rule replace $128$ by $256$ in both $D_k$
and the formula for $t$, start at $m=128$ and take steps
$64,32,16,8,4,2,1$. A trial that fails at the center can be discarded
by the convexity argument above. The program itself chooses the first
successful test using the corner bounds.

Both traversals close with the counts in Table~\ref{tab:second}.
For each root the leaf volumes sum to $4096^6$.

\begin{table}[htbp]
\centering
\caption{Subdivision using the corner inequalities and reversed
coordinate order.}\label{tab:second}
\small
\begin{tabular}{@{}crrrrrrr@{}}
\hline
$d$ & Splits & Test 1 & Test 2 & Test 3 & Test 4 & Leaves & Depth\\
\hline
1 & 3\,900 & 973 & 0 & 2\,928 & 0 & 3\,901 & 23\\
2 & 143\,397 & 22\,121 & 0 & 112\,335 & 8\,942 & 143\,398 & 40\\
\hline
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}